\documentclass[11pt]{article}
\usepackage[a4paper,left=27mm,right=27mm,top=24mm,bottom=24mm,headheight=15pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,tikz,xcolor,fancyhdr}
\definecolor{ink}{HTML}{162D40}
\definecolor{sea}{HTML}{006863}
\colorlet{greenblue}{sea}
\definecolor{copper}{HTML}{B34425}
\colorlet{rust}{copper}
\definecolor{slate}{HTML}{476170}
\definecolor{fog}{HTML}{EAF5F3}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
pdftitle={Two problems on conics through five points},pdfauthor={Arseniy Akopyan},
pdfsubject={Problem A33 of Croft, Falconer and Guy}]{hyperref}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\E}{\textnormal{\textbf{E}}}
\newcommand{\Hy}{\textnormal{\textbf{H}}}
\newcommand{\sect}[1]{\clearpage\section{#1}}
\newcommand{\topic}[1]{\par\medskip\noindent{\color{sea}\bfseries #1.}\enspace}
\newcommand{\drawing}[2]{\par\medskip\begingroup\centering #1\par\smallskip
\refstepcounter{figure}\begin{minipage}{.965\linewidth}\small\textbf{Figure \thefigure.}\enspace #2\end{minipage}\par\endgroup\medskip}
\newtheoremstyle{result}{7pt}{5pt}{\itshape}{}{\bfseries\color{sea}}{.}{.5em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{prop}{Proposition}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Two problems on conics through five points\par}
\vspace{7pt}
{\large Arseniy Akopyan\par}
\vspace{1pt}
{\small\href{mailto:akopjan@gmail.com}{\texttt{akopjan@gmail.com}}}
\end{center}

\begin{abstract}
We answer two questions from Problem A33 of Croft, Falconer and Guy.
Six conics obtained by omitting one of six points can be similar only if they coincide.
For Reznick's question we use the circular order of pairs of marks to decide
whether every five points of a set give an ellipse, or every five give a hyperbola.
For ellipses we obtain two simpler tests, one using consecutive vertices
and one comparing affine length with area.
\end{abstract}

\noindent Five points in the plane, no three collinear, determine a unique conic.
What can one say about a set of points if all the conics obtained this way
have the same shape? What if they merely have the same type? Both questions
appear in \emph{Unsolved Problems in Geometry}~\cite[A33, p.~43]{cfg}.

\begin{theorem}[Six conics]\label{six}
Let \(P_1,\ldots,P_6\) be distinct points in the plane, no three collinear.
For each \(i\), let \(C_i\) be the conic through the five points other than \(P_i\).
If the six conics are pairwise similar, they coincide.
\end{theorem}

The six conics can be distinct ellipses. How many five-point subsets must we
check to know that \emph{all} of them give ellipses? For a convex decagon,
only ten of the \(252\) choices need to be checked. Take five consecutive vertices
in each of the ten possible ways.

\drawing{\begin{tikzpicture}[scale=.855,line cap=round,line join=round]
\begin{scope}[xshift=0.0cm]
\draw[slate,line width=.75pt] (-1.8874030,-0.7273976) -- (-1.3112213,-1.5059107) -- (0.0000000,-1.9084375) -- (1.3112213,-1.5059107) -- (1.8874030,-0.7273976) -- (1.8597597,0.4901294) -- (1.0046526,1.6816163) -- (0.0000000,2.0315625) -- (-1.0046526,1.6816163) -- (-1.8597597,0.4901294) -- cycle;
\draw[copper,line width=1.05pt,dash pattern=on 3pt off 2.2pt] (-0.0000000,-0.3824188) ellipse [x radius=1.9375620cm,y radius=1.5260187cm];
\filldraw[fill=greenblue,draw=white,line width=.45pt] (-1.8874030,-0.7273976) circle (2.85pt);
\filldraw[fill=greenblue,draw=white,line width=.45pt] (-1.3112213,-1.5059107) circle (2.85pt);
\filldraw[fill=greenblue,draw=white,line width=.45pt] (0.0000000,-1.9084375) circle (2.85pt);
\filldraw[fill=greenblue,draw=white,line width=.45pt] (1.3112213,-1.5059107) circle (2.85pt);
\filldraw[fill=greenblue,draw=white,line width=.45pt] (1.8874030,-0.7273976) circle (2.85pt);
\filldraw[fill=white,draw=slate,line width=.75pt] (1.8597597,0.4901294) circle (1.8pt);
\filldraw[fill=white,draw=slate,line width=.75pt] (1.0046526,1.6816163) circle (1.8pt);
\filldraw[fill=white,draw=slate,line width=.75pt] (0.0000000,2.0315625) circle (1.8pt);
\filldraw[fill=white,draw=slate,line width=.75pt] (-1.0046526,1.6816163) circle (1.8pt);
\filldraw[fill=white,draw=slate,line width=.75pt] (-1.8597597,0.4901294) circle (1.8pt);
\end{scope}
\begin{scope}[xshift=5.7cm]
\draw[slate,line width=.75pt] (-1.8874030,-0.7273976) -- (-1.3112213,-1.5059107) -- (0.0000000,-1.9084375) -- (1.3112213,-1.5059107) -- (1.8874030,-0.7273976) -- (1.8597597,0.4901294) -- (1.0046526,1.6816163) -- (0.0000000,2.0315625) -- (-1.0046526,1.6816163) -- (-1.8597597,0.4901294) -- cycle;
\draw[copper,line width=1.05pt,dash pattern=on 3pt off 2.2pt] (0.0000000,0.0104032) ellipse [x radius=2.0445832cm,y radius=1.9188407cm];
\filldraw[fill=greenblue,draw=white,line width=.45pt] (-1.8874030,-0.7273976) circle (2.85pt);
\filldraw[fill=white,draw=slate,line width=.75pt] (-1.3112213,-1.5059107) circle (1.8pt);
\filldraw[fill=greenblue,draw=white,line width=.45pt] (0.0000000,-1.9084375) circle (2.85pt);
\filldraw[fill=white,draw=slate,line width=.75pt] (1.3112213,-1.5059107) circle (1.8pt);
\filldraw[fill=greenblue,draw=white,line width=.45pt] (1.8874030,-0.7273976) circle (2.85pt);
\filldraw[fill=white,draw=slate,line width=.75pt] (1.8597597,0.4901294) circle (1.8pt);
\filldraw[fill=greenblue,draw=white,line width=.45pt] (1.0046526,1.6816163) circle (2.85pt);
\filldraw[fill=white,draw=slate,line width=.75pt] (0.0000000,2.0315625) circle (1.8pt);
\filldraw[fill=greenblue,draw=white,line width=.45pt] (-1.0046526,1.6816163) circle (2.85pt);
\filldraw[fill=white,draw=slate,line width=.75pt] (-1.8597597,0.4901294) circle (1.8pt);
\end{scope}
\begin{scope}[xshift=11.3cm]
\fill[greenblue!12] (-2,0.18) arc[start angle=180,end angle=360,x radius=2cm,y radius=1.64cm] -- cycle;
\draw[slate,line width=.8pt] (2,0.18) arc[start angle=0,end angle=180,x radius=2cm,y radius=1.64cm];
\draw[slate,line width=.8pt] (-2,0.18)--(2,0.18);
\draw[greenblue,line width=1.45pt] (-2,0.18) arc[start angle=180,end angle=360,x radius=2cm,y radius=1.64cm];
\foreach \xx in {-2,2}{\fill[ink] (\xx,0.18) circle (2.4pt);}
\node[ink] at (0,-.49) {\(S\)};
\node[greenblue,below] at (0,-1.46) {\(\gamma\)};
\end{scope}
\end{tikzpicture}}{Ellipses through five consecutive vertices (left) and five alternate vertices
(center) of the same decagon. At right, an arc \(\gamma\) and the region of area \(S\) cut off by its chord.}

\noindent A finite set is in \emph{strictly convex position} if every point is a vertex of its convex hull.
We read the vertices in cyclic order.

\begin{theorem}[Finite sets]\label{finite}
Let \(P\) be a set of \(n\ge5\) points in the plane. Every five points of \(P\)
lie on an ellipse if and only if
\begin{enumerate}
\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\item \(P\) is in strictly convex position, and
\item every five consecutive vertices of its convex hull lie on an ellipse.
\end{enumerate}
\end{theorem}

\noindent A closed curve has no consecutive points. For an arc \(\gamma\) on the boundary of a convex body,
let \(S(\gamma)\) be the area between the arc and its chord. Its \emph{affine length} is
\(L(\gamma)=\int_\gamma\kappa^{1/3}\,\dd s\), where \(s\) is Euclidean arclength and
\(\kappa\) is the Euclidean curvature, defined almost everywhere.

\begin{theorem}[Closed curves]\label{closed}
Let \(\Gamma\) be a simple closed plane curve and let \(K\) be its convex hull.
Every five distinct points of \(\Gamma\) lie on an ellipse if and only if
every arc \(\gamma\) of \(\partial K\) with distinct endpoints satisfies
\begin{equation}\label{cap}
                       L(\gamma)^3>12\,S(\gamma).
\end{equation}
\end{theorem}
\noindent No smoothness or convexity is assumed. It suffices to test all sufficiently short arcs.

\sect{Six conics and one quadratic relation}\label{sec:six}

In 1943 Kelly asked whether six \emph{congruent} conics obtained by omitting
one point must coincide~\cite{monthly}. He treated rectangular hyperbolas
\cite{kelly}. In 1962 Sch\"affer~\cite{schaffer} returned to the question,
and Seidel and van Vollenhoven announced the ellipse
case~\cite{seidel}. Blumenthal treated pairs of lines~\cite[Theorem~61.1]{blum}.
The remaining congruence case, arbitrary hyperbolas, was settled by
Olson~\cite{olson} in 1974. Klee's account~\cite[note~18]{klee} describes
the problem shortly before Olson's solution.

Parabolas have a different history. Durell asked which of the three types
could occur for all six conics, with the conics distinct. In his account
of the problem, Pedoe~\cite[pp.~718--720]{pedoe} credits Beniamino Segre
with the answer. One can obtain all ellipses or all hyperbolas, even for
arbitrarily large finite sets. Six distinct parabolas are impossible.
This already settles similarity for parabolas, since all parabolas are similar.

Olson also exhibited six distinct ellipses falling into two triples of
congruent ellipses~\cite{olson,monthly}. Could all six have the same axis ratio?
This is the ellipse case of the similarity question in A33. We give a single
argument for all types. It uses the following elementary fact about the Gale transform~\cite[\S\S 1 and 5]{gale}.

\begin{lemma}\label{galelemma}
Let \(A,B\) be real \(3\times6\) matrices of rank three with \(AB^{\top}=0\).
A nonzero homogeneous quadratic form vanishes on all the columns of \(A\)
if and only if one does so on all the columns of \(B\).
\end{lemma}
\begin{proof}
Changing the bases of the two row spaces and permuting the columns
simultaneously, we may write \(A=(I\mid U)\) and \(B=(-U^{\top}\mid I)\)
for a \(3\times3\) matrix \(U=(u_{ij})\). A quadratic form that vanishes on
the coordinate vectors is a linear combination of \(yz,zx,xy\).
Thus the condition on \(A\) is \(\det M(U)=0\), where column \(j\) of the
matrix \(M(U)\) is \((u_{2j}u_{3j},u_{3j}u_{1j},u_{1j}u_{2j})^{\top}\).

If all entries are nonzero, factoring a product from each column gives
\[
       \det M(U)=\left(\prod_{i,j}u_{ij}\right)
                         \det\bigl((1/u_{ij})_{i,j=1}^3\bigr).
\]
The right side is unchanged by transposition. Hence \(\det M(U)=\det M(U^{\top})\)
for every \(U\), by continuity. This is the desired equivalence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{six}]
Suppose no conic contains all six points. Evaluation at the six points is
then an isomorphism from the space of polynomials of degree at most two
onto \(\R^6\). Let \(f_i\) be the polynomial with \(f_i(P_j)=\delta_{ij}\).
Its zero set is \(C_i\). Write \(a_ix^2+2b_i xy+c_i y^2\) for its quadratic part.

Let \(A\) have columns \((1,x_i,y_i)^{\top}\), where \(P_i=(x_i,y_i)\),
and let \(B\) have columns \((a_i,b_i,c_i)^{\top}\).
\(A\) has rank three by noncollinearity. So does \(B\), since the \(f_i\) form a basis and taking the quadratic
part is surjective. Interpolating an affine function \(h\) gives
\(h=\sum_i h(P_i)f_i\). Comparing quadratic parts for \(h=1,x,y\) gives
\(AB^{\top}=0\).

Under a similarity the symmetric matrix of the quadratic part changes by
orthogonal conjugation and a nonzero scalar. Its determinant and squared
trace therefore scale alike. They cannot both vanish for a nonzero real
symmetric matrix. Thus for some fixed real \(\alpha,\beta\), not both zero,
\[
                   \alpha(a_i c_i-b_i^2)+\beta(a_i+c_i)^2=0
                   \qquad (i=1,\ldots,6).
\]
Lemma~\ref{galelemma} now puts the columns of \(A\) on a conic.
Setting the first coordinate equal to one gives a nonzero quadratic polynomial vanishing at all six points, a contradiction.
\end{proof}

\sect{Reznick's question for arbitrary sets}\label{sec:disk}

Croft, Falconer and Guy~\cite[A33]{cfg} attribute the second question to
Reznick. What can be said of an infinite plane set, in particular a union
of rectifiable curves, if every five of its points determine an ellipse?
What if they always determine a hyperbola? Write \(\E\) and \(\Hy\) for
these two properties, respectively.

The book suggests the oval \(\lvert x\rvert^{2.001}+\lvert y\rvert^{2.001}=1\)
as a possible example of \(\E\). Georgiou~\cite[Theorem~2 and Corollary~3]{geo}
disproved this suggestion. Fix \(p>2\) and five real numbers
\(0<t_1<\cdots<t_5\). On the oval \(\lvert x\rvert^p+\lvert y\rvert^p=1\),
the five points with \(x>0\) and ordinates \(\varepsilon t_i\) give a
hyperbola for every sufficiently small \(\varepsilon>0\).
He also proved that the graph \(y=x^p\), \(x>0\), has
\(\Hy\)~\cite[Proposition~5]{geo}. Section~\ref{sec:examples} gives examples of \(\E\).

\topic{A circle of directions}
Let \(P\) be any set of at least five points in the real plane, no three
collinear. Fix three points of \(P\) and choose affine coordinates in which
they are \((0,0),(1,0),(0,1)\). For each remaining point \(R=(p,q)\),
mark on the unit circle the solutions \((u,v)\) of
\begin{equation}\label{disk}
       (1+u)(p^2-p)+2vpq+(1-u)(q^2-q)=0 .
\end{equation}
Join the two marks by a chord \(J_R\). If there are no marks, put \(J_R=\varnothing\).
A single mark is impossible. Substituting \((u,v)=(\cos 2\theta,\sin 2\theta)\)
in~\eqref{disk} gives twice the value at \((\cos\theta,\sin\theta)\) of a
quadratic form of determinant \(pq(1-p-q)\ne0\).

\begin{prop}\label{chords}
The set \(P\) has \(\E\) if and only if, for every initial triangle, the
chords cross pairwise in the open disk. It has \(\Hy\) if and only if,
for every initial triangle, the chords are pairwise disjoint, including
their endpoints.
\end{prop}

\drawing{\begin{tikzpicture}[x=1.27cm,y=1.27cm]
\foreach \xx/\hh/\lab in {0/.33/ellipse,3.65/1/parabola,7.3/1.39/hyperbola}{
\begin{scope}[shift={(\xx,0)}]
\draw[fill=fog,draw=sea,thick] (0,0) circle (1);
\begin{scope}[rotate=12]\draw[ink,thick] (-1.1,0)--(1.65,0);
\draw[rust,very thick] ({\hh-1.52},-1.14)--({\hh+.8},.6);
\fill[ink] (\hh,0) circle (2pt);\end{scope}
\node[below] at (0,-1.36) {\small\lab};
\end{scope}}
\end{tikzpicture}}{The two lines corresponding to two further points. Their intersection
determines the type of the conic through the five points. Parallel lines give a hyperbola.}

\begin{proof}
A conic through the triangle has equation
\(a(x^2-x)+2bxy+c(y^2-y)=0\).
Two further points impose independent linear conditions on \((a,b,c)\).
Indeed, on five points evaluation of quadratics has rank five. To separate
any one point from the other four, multiply the equations of two lines
pairing those four. The unique conic through all five is nondegenerate,
since two lines cannot contain them.

When \(a+c\ne0\), scale the equation so that \(a+c=2\) and put
\(u=(a-c)/2,\ v=b\). Each further point gives precisely~\eqref{disk}.
The determinant \(ac-b^2=1-u^2-v^2\) is positive, zero or negative
according as the conic is an ellipse, a parabola or a hyperbola.
If \(a+c=0\), the lines are parallel and \(ac-b^2=-a^2-b^2<0\).
\end{proof}

For a union of arcs the criterion also tests choices of points on different
components. It uses only the circular order of the marks, recording empty pairs and
ties. Two chords cross precisely when their endpoints alternate. The next two tests use the order of the points
on the original boundary instead.

\sect{Five points on a lower boundary}\label{sec:boundary}

We now reduce both geometric tests to the sign of a divided difference.
Let \(K\) be a compact convex body in the plane. In any affine coordinates
its \emph{lower boundary} is the graph of the convex function
\(f(x)=\min\{y:(x,y)\in K\}\) on the projection interval \([a,b]\).
At a vertical side we take its lower endpoint. The upper boundary is
defined by a maximum. Convexity and compactness give continuity up to the ends.

For real nodes \(x_1<\cdots<x_5\) and real ordinates \(y_1,\ldots,y_5\),
let \(D\) be the coefficient of \(x^4\) in their interpolating polynomial
of degree at most four. Lagrange interpolation gives
\begin{equation}\label{D}
          D=\sum_{i=1}^5 \frac{y_i}{\prod_{j\ne i}(x_i-x_j)} .
\end{equation}
In particular, lowering the first or last ordinate decreases \(D\).
For data from a function \(f\) we write \(D[f;x_1,\ldots,x_5]\).

\begin{lemma}\label{ellD}
If five points on a lower boundary with distinct abscissas lie on an
ellipse, then \(D>0\).
\end{lemma}
\begin{proof}
By convexity and noncollinearity the three middle points lie strictly below the chord of the outer two.
Since the chord belongs to the filled ellipse, these three points lie on the
lower half of the ellipse. Its graph \(e\) is an affine function plus a
positive multiple of \(-\sqrt{1-t^2}\), where \(t\) is a nonconstant
affine function of \(x\). By~\eqref{D}, \(D\ge D[e;x_1,\ldots,x_5]\).
The latter equals \(e^{(4)}(\xi)/24\) at some interior point \(\xi\),
by four applications of Rolle's theorem. It is positive, since
\[
             \frac{\dd^4}{\dd t^4}(-\sqrt{1-t^2})
                  =\frac{3(1+4t^2)}{(1-t^2)^{7/2}} .
\]
Only continuity is needed at the extreme nodes.
\end{proof}

The converse requires us to vary the coordinates. A pentagon on a hyperbola can have \(D>0\) in one coordinate system and \(D<0\) in another.
There is a second difficulty. Changing coordinates may move an outer
vertex to the upper boundary.

\begin{lemma}\label{bad}
Let \(P\) be the set of vertices of a convex polygon \(K\), or the whole
boundary of a strictly convex body \(K\). If some five points of \(P\)
do not lie on an ellipse, then in suitable affine coordinates there are
five points of \(P\) on the lower boundary with distinct abscissas and \(D\le0\).
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{finite} from the lemmas]
If a point of \(P\) belongs to the convex hull of the others, it belongs
to the convex hull of at most three of them by Carath\'eodory's theorem.
Extend these points to a set of five. They cannot lie on an ellipse,
since every point of an ellipse is extreme in its convex hull.

Conversely, suppose the two stated conditions hold. In any affine coordinates
the lower vertices, ordered by abscissa, form a consecutive chain in the
polygon. Every five consecutive vertices of this chain have \(D>0\)
by Lemma~\ref{ellD}. Hence \(D>0\) for every five vertices of the chain.

Indeed, insert a missing node \(z\) between the first and last selected
nodes. Write \(D_L,D_R\) for the fourth differences of the first and
last five of the resulting six nodes. By~\eqref{D},
\[
             D=\frac{z-x_1}{x_5-x_1}D_L+
                       \frac{x_5-z}{x_5-x_1}D_R .
\]
Both new selections span fewer edges of the chain, so induction applies.
Lemma~\ref{bad} finishes the proof.
\end{proof}

\sect{Detecting a parabola or a hyperbola}\label{sec:bad}

\begin{proof}[Proof of Lemma~\ref{bad}]
We first place the five points \(P_i=(x_i,y_i)\), numbered
so that \(x_1<\cdots<x_5\), in a coordinate system with the following
property. There is a strictly convex quadratic polynomial \(Q\) such that
\begin{equation}\label{signs}
       y_1\le Q(x_1),\quad y_i=Q(x_i)\ (i=2,3,4),\quad y_5\le Q(x_5).
\end{equation}
If the conic is a parabola, take it to \(y=x^2\).

Suppose it is a hyperbola. All five points lie on one branch.
Indeed, otherwise there are three on one branch and a fourth on the other.
Parametrize the hyperbola by \(H(t)=(t,1/t)\). After a central reflection if necessary, we have parameters
\(r<0<t_1<t_2<t_3\) for these four points. The middle point \(H(t_2)\)
is inside the triangle with vertices \(H(r),H(t_1),H(t_3)\), contrary to
convex position. To check the three sides, use the identity
\[
       \det\big(H(v)-H(u),H(w)-H(u)\big)
                 =\frac{(v-u)(w-u)(w-v)}{uvw}.
\]

Write the five parameters on the positive branch as \(0<t_1<\cdots<t_5\).
We choose coordinates so that a parabola through the first four points
opens upwards and the fifth point lies below it.
Put \(k=\sqrt{t_1t_2t_3t_4}\) and use the affine coordinates
\[
                        x=t-k/t,\qquad y=t+k/t
\]
on the hyperbola. The abscissa increases with \(t\). Let \(e_j\) be the
\(j\)-th elementary symmetric function of \(t_1,\ldots,t_4\). Expansion gives
\begin{align*}
 \frac{\prod_{i=1}^4(t-t_i)}{t^2}
 &=t^2+k^2/t^2-e_1t-e_3/t+e_2\\
 &=x^2+2k+e_2-\tfrac12(e_1-e_3/k)x-\tfrac12(e_1+e_3/k)y .
\end{align*}
The last expression has the form \(c(Q(x)-y)\) with \(c>0\) and \(Q\)
strictly convex. It vanishes at the first four points and is positive at
the fifth, proving~\eqref{signs}.

\drawing{\begin{tikzpicture}[line join=round,line cap=round]
\begin{scope}[x=1.12cm,y=1.02cm]
\pgfmathsetmacro{\m}{(sqrt(1.5*1.5+.64)-sqrt(.7*.7+.64))/(1.5*1.5-.7*.7)}
\pgfmathsetmacro{\bval}{1.7-\m*2.25}
\draw[sea,very thick] plot[domain=-2.04:2.8,samples=81] (\x,{sqrt(\x*\x+.64)});
\draw[copper,dashed,thick] plot[domain=-2.04:2.72,samples=81] (\x,{\m*\x*\x+\bval});
\draw[slate,densely dotted,thick] (2.55,{sqrt(2.55*2.55+.64)}) -- (2.55,{\m*2.55*2.55+\bval});
\foreach \a in {-1.5,-.7,.7,1.5,2.55}{\filldraw[draw=white,fill=ink,line width=.5pt] (\a,{sqrt(\a*\a+.64)}) circle (2.6pt);}
\node[below right,ink] at (2.49,2.7) {\small \(P_5\)};
\node[below,sea] at (0,.76) {\small \(H\)};
\end{scope}
\begin{scope}[shift={(10cm,.4cm)},x=1.04cm,y=1cm]
\filldraw[fill=fog,draw=slate,thick] (-2.55,1.52)--(-1,.5)--(0,0)--(1,.5)--(2,2)--(0,2.65)--(-2,2)--cycle;
\draw[sea,very thick](-2.55,1.52)--(-1,.5)--(0,0)--(1,.5)--(2,2);
\draw[copper,thick,dashed] plot[domain=-2.38:2.38,samples=80] (\x,{.5*\x*\x});
\foreach \a in {-2,-1,0,1,2}{\filldraw[draw=white,fill=ink,line width=.5pt] (\a,{.5*\a*\a}) circle (2.6pt);}
\fill[sea] (-2.55,1.52) circle (2.5pt);
\fill[slate] (0,2.65) circle (1.45pt);
\node[below left,sea] at (-2.5,1.5) {\small \(A\)};
\node[above right,ink] at (-2,2.06) {\small \(P_1\)};
\node[below left,ink] at (-.95,.48) {\small \(P_2\)};
\node[slate] at (.35,1.52) {\(K\)};
\end{scope}
\end{tikzpicture}}{Left, the parabola through the first four points passes above the fifth.
Right, the upper vertex \(P_1\) can be replaced by the leftmost lower vertex \(A\).
The dashed curves are parabolas.}

In these coordinates the five points lie on a strictly convex graph,
either \(y=x^2\) or \(y=\sqrt{x^2+4k}\). Each middle point lies strictly
below the chord joining its neighbors, so it belongs to the lower boundary. If \(P_1\) does not,
it lies on the upper graph \(g\). The concave function \(g-Q\) is
nonpositive at \(x_1\) and nonnegative at \(x_2\). Hence it is nonpositive
to the left of \(x_1\). Replace \(P_1\) by the leftmost lower point
\(A=(a,f(a))\), which satisfies \(f(a)\le g(a)\le Q(a)\).
The same argument applies at the right end.
The resulting lower points still satisfy~\eqref{signs}. Formula~\eqref{D}
now gives \(D\le D[Q]=0\).
\end{proof}

\sect{From areas to ellipses}\label{sec:area}

Let \(\Gamma\) be a simple closed curve and \(K=\operatorname{conv}\Gamma\).
Either hypothesis in Theorem~\ref{closed} implies that \(K\) is strictly
convex and \(\Gamma=\partial K\). Indeed, under \(\E\), every finite subset
of \(\Gamma\) with at least five points is in strictly convex position.
Thus every point of \(\Gamma\) is extreme in \(K\), so \(\Gamma\subseteq\partial K\).
Under~\eqref{cap}, a boundary segment is impossible because it would have
\(L=S=0\). Hence every boundary point is extreme in \(K\) and belongs to
\(\Gamma\), giving the reverse inclusion. Either inclusion is equality,
since no circle is homeomorphic to a proper subset of a circle.
Under \(\E\), equality also rules out boundary segments.

On a lower graph \(y=f(x)\) the affine length element is
\(\dd L=(f'')^{1/3}\dd x\). Indeed, the factors involving \(f'\) in
\(\kappa^{1/3}\) and \(\dd s\) cancel. A convex function has a second
derivative almost everywhere, given by the a.e.\ derivative of its monotone
right derivative. In a regular parameter \(t\) along a curve \(r\) this element is
\(\lvert\det(r',r'')\rvert^{1/3}\dd t\) wherever the derivatives exist.
Thus \(L^3\) and \(S\) both scale by the absolute determinant of an affine
change of coordinates. For \(f(x)=x^2/2\) on an interval of width \(h\),
\(L=h\) and \(S=h^3/12\), explaining the constant in~\eqref{cap}.

\begin{lemma}\label{regular}
In a lower boundary chart \(y=f(x)\), either \(\E\) or~\eqref{cap} implies
that \(f\) is \(C^2\) on the open projection interval and \(f''\) is strictly convex.
\end{lemma}
\begin{proof}
On each compact subinterval, smooth \(f\) by convolution with a nonnegative
smooth kernel of mass one supported in \([-\varepsilon,\varepsilon]\).
Write \(g=f_\varepsilon\). Under \(\E\), the positive fourth differences
of Lemma~\ref{ellD} remain positive on averaging translates. Coalescing
the nodes gives \(g^{(4)}\ge0\).

Under~\eqref{cap}, take an interval \([a,b]\) inside the chart of width \(h=b-a\).
H\"older's inequality and monotonicity of the one-sided derivatives give
\begin{equation}\label{linear}
 h^2\bigl(f'_-(b)-f'_+(a)\bigr)
 \ \ge\ h^2\int_a^b f''\,\dd x\ \ge\ L^3\
 >\ 6h\bigl(f(a)+f(b)\bigr)-12\int_a^b f\,\dd x .
\end{equation}
The last expression is \(12S\), by integration of the chord minus the graph. The outer inequality is linear in \(f\),
so it holds for \(g\) as well. Here the one-sided derivatives agree almost
everywhere, and \(f\) is locally Lipschitz. Integrating by parts gives
\[
 0<h^2(g'(b)-g'(a))-6h(g(a)+g(b))+12\int_a^b g\,\dd x
       =\frac12\int_a^b (x-a)^2(b-x)^2g^{(4)}(x)\,\dd x .
\]
Shrinking the interval gives \(g^{(4)}\ge0\) again.

Thus \(g''\) is nonnegative and convex. Its integrals on compact subintervals
are uniformly bounded, since secant slopes on a larger interval bound \(g'\).
A convex function is bounded above by its average on any centered interval.
This bounds \(g''\) locally, and secant slopes then give local equicontinuity.
By Arzel\`a--Ascoli a subsequence converges locally uniformly to a continuous
convex function. Integrating twice, using \(g\to f\) to fix the two constants,
identifies the limit with \(f''\). An affine piece of \(f''\) would make \(f\)
cubic there, contradicting either Lemma~\ref{ellD} or the strict outer
inequality in~\eqref{linear}.
\end{proof}

\noindent\emph{Sufficiency in Theorem~\ref{closed}.}
If \(D\le0\) for five lower points, their interpolating polynomial \(q\)
has concave \(q''\). By Rolle's theorem, \(f''-q''\) has at least three
interior zeros. This contradicts strict convexity. Lemma~\ref{bad} applies.

\topic{Locality}
The argument only uses~\eqref{cap} on short arcs. Indeed Lemma~\ref{regular} gives local strict convexity of \(f''\). On an interval
this implies strict convexity, since any failure would give an interior
local maximum after subtraction of a chord. Thus it suffices to have~\eqref{cap} on all
arcs shorter than some fixed positive Euclidean length.

\sect{From ellipses to areas}\label{sec:length}

Suppose that every five points of \(\Gamma\) lie on an ellipse.
Lemma~\ref{regular} applies in every affine coordinate system. Each point
lies in the interior of a lower graph in some coordinates, since we can
take the positive vertical direction from that point towards an interior
point of \(K\). Thus \(\Gamma\) is \(C^2\). We orient it counterclockwise.

The idea is to compare two tangents with the affine length of the intervening
arc. At a point of positive Euclidean curvature let \(T\) denote the tangent
vector with respect to affine arclength. In a lower graph chart of determinant one, put \(p=f'\) and \(F=f''\). Then \(T=(1,p)/F^{1/3}\).

\begin{lemma}\label{tangent}
The Euclidean curvature is positive everywhere. For every positively
oriented proper arc from a point \(A\) to a distinct point \(B\), of affine
length \(\ell\), one has
\begin{equation}\label{pair}
                         \det(T(A),T(B))<\ell .
\end{equation}
\end{lemma}
\begin{proof}
First assume the endpoint curvatures are positive and the tangent turns
by less than \(\pi\). Rotate the axes so that every tangent along the arc
has positive horizontal component. The whole arc is then a lower graph.
Let \(p_A<p_B\) be the endpoint slopes.

We can arrange that the second derivative is one at both ends. Indeed,
let \(m(p)=a+bp\) be the affine function taking the values
\(F(A)^{1/3},F(B)^{1/3}\) at \(p_A,p_B\), respectively. It is positive
between them. Choose \(c,d\) so that \(ad-bc=1\), and set
\(X=ax+by,\ Y=cx+dy\). For the transformed graph \(Y=g(X)\) we have
\[
      \frac{\dd X}{\dd x}=m(p),\qquad
      g'(X)=\frac{c+dp}{m(p)},\qquad
      g''(X)=\frac{F(x)}{m(p)^3}.
\]
The change of coordinates preserves determinants and affine length.
By Lemma~\ref{regular}, \(g''\) is strictly convex. Its endpoint values
are both one, so \(0\le g''<1\) in the interior, with at most one zero.
Consequently
\[
 \ell=\int_{X_A}^{X_B}(g'')^{1/3}\,\dd X
        >\int_{X_A}^{X_B}g''\,\dd X
        =g'(X_B)-g'(X_A)=\det(T(A),T(B)).
\]

If \(F\) vanished at an interior point of a chart, fix a nearby point \(A\)
to its left with \(F(A)>0\). As \(B\) approaches the zero from the left,
the determinant in the original chart is
\((p_B-p_A)/(F(A)F(B))^{1/3}\). It tends to infinity, since \(p\) is
strictly increasing. The arc lengths stay bounded, a contradiction.
Finally, for a tangent turn between \(\pi\) and \(2\pi\) the determinant
is nonpositive. This covers every remaining arc of a strictly convex oval.
\end{proof}

\begin{proof}[Necessity in Theorem~\ref{closed}]
Parametrize the chosen arc by affine arclength as \(r:[0,L]\to\R^2\)
and write \(T(t)=r'(t)\). With the origin at \(r(0)\), the closing chord
contributes zero to the signed area integral. Green's formula and
Lemma~\ref{tangent} give
\[
 2S=\int_0^L\det(r(t)-r(0),T(t))\,\dd t
   =\int_0^L\!\!\int_0^t\det(T(s),T(t))\,\dd s\,\dd t
   <\int_0^L\!\!\int_0^t(t-s)\,\dd s\,\dd t=\frac{L^3}{6}.
\]
This proves~\eqref{cap}, even when the tangent turns by more than \(\pi\).
\end{proof}

\topic{The oval suggested in A33}
The proof also settles the full family \(\lvert x\rvert^p+\lvert y\rvert^p=1\),
\(p>1\). Near \((1,0)\) its graph is \(x=1-\lvert y\rvert^p/p+O(\lvert y\rvert^{2p})\).
For \(1<p<2\) it is not \(C^2\), and for \(p>2\) its curvature there is zero.
Thus only the circle, \(p=2\), has \(\E\).

\sect{A smooth test and a family of examples}\label{sec:examples}

Let \(\Gamma\) now be a \(C^4\) strictly convex oval with positive Euclidean
curvature. For a counterclockwise parametrization \(r\) by affine arclength
\(t\), the tangent \(T=r'\) satisfies \(\det(T,T')=1\). Thus \(T''=-\mu T\)
for a real function \(\mu\), the \emph{affine curvature}.

\begin{prop}\label{smooth}
The oval \(\Gamma\) has \(\E\) if and only if \(\mu\ge0\) everywhere
and \(\mu\) vanishes on no nontrivial arc.
\end{prop}
\begin{proof}
Fix \(t\). The function \(d(h)=\det(T(t),T(t+h))\) satisfies
\(d''(h)=-\mu(t+h)d(h)\), \(d(0)=0\) and \(d'(0)=1\).
Under \(\E\), Lemma~\ref{tangent} gives \(d(h)<h\) for small \(h>0\).
If \(\mu(t)<0\), then \(d''(h)>0\) for small positive \(h\), which is
impossible. On an interval of zero curvature we would have \(d(h)=h\).

Conversely, in any oriented area-preserving lower chart \(y=f(x)\)
put \(u=(f'')^{-2/3}\). The first component of \(T\) is \(\sqrt{u}\) and
\(\dd/\dd t=\sqrt{u}\,\dd/\dd x\). Comparing first components in
\(T''=-\mu T\) gives
\begin{equation}\label{affcurv}
                         \mu=-\tfrac12 u''(x).
\end{equation}
Thus \(u\) is strictly concave. Since \(z\mapsto z^{-3/2}\) is decreasing and
convex on the positive axis, \(f''=u^{-3/2}\) is strictly convex.
This holds in every lower chart, as we can reverse the horizontal coordinate and
rescale the vertical one. The Rolle argument at the end of
Section~\ref{sec:area} proves \(\E\).
\end{proof}

Classically, the sign of \(\mu\) determines the type of the osculating
conic~\cite[\S 2C and the discussion before Corollary~4.2]{tu}.
Howard~\cite[Theorem~4.1 and (4.1)]{howard} compares areas of smooth arcs
of equal affine length. Comparison with a parabola gives \(12S\le L^3\)
for \(\mu\ge0\). Here the strict inequalities on all arcs recover the
five-point property even when no initial differentiability is available.

\topic{An exact threshold}
For a real parameter \(|\varepsilon|<1\), let \(r_\varepsilon\) be a plane
curve with velocity \(r_\varepsilon'(\theta)=\rho(\theta)(\cos\theta,\sin\theta)\),
where \(\rho(\theta)=1+\varepsilon\cos3\theta\). It closes after one turn by
orthogonality. Every linear projection in a nonzero direction has a unique
maximum and minimum in a period, so each tangent strictly supports the
curve. Its radius of curvature is \(\rho\), which lacks period \(\pi\)
unless \(\varepsilon=0\). Thus the other ovals are not centrally symmetric.

\drawing{\begin{tikzpicture}[line join=round,line cap=round]
\foreach \xpos/\amp in {0/0,4.6/.25,9.2/.5}{
\begin{scope}[shift={(\xpos,0)},scale=1.42]
\draw[sea,line width=1.05pt,fill=fog] plot[domain=0:360,samples=121,variable=\ttt] ({sin(\ttt)+\amp*(sin(4*\ttt)/8+sin(2*\ttt)/4)},{-cos(\ttt)+\amp*(-cos(4*\ttt)/8+cos(2*\ttt)/4)}) -- cycle;
\ifdim\amp pt=.25pt
\foreach \ang in {60,180,300}{\fill[copper] ({sin(\ang)+\amp*(sin(4*\ang)/8+sin(2*\ang)/4)},{-cos(\ang)+\amp*(-cos(4*\ang)/8+cos(2*\ang)/4)}) circle (1.75pt);}
\fi
\ifdim\amp pt=.5pt
\foreach \ang in {60,180,300}{
\pgfmathsetmacro{\aaa}{\ang-acos(.8)/3}
\pgfmathsetmacro{\bbb}{\ang+acos(.8)/3}
\draw[copper,line width=2.1pt] plot[domain=\aaa:\bbb,samples=19,variable=\ttt] ({sin(\ttt)+\amp*(sin(4*\ttt)/8+sin(2*\ttt)/4)},{-cos(\ttt)+\amp*(-cos(4*\ttt)/8+cos(2*\ttt)/4)});
}
\fi
\end{scope}}
\end{tikzpicture}}{The ovals for \(\varepsilon=0,\ 1/4,\ 1/2\). Dots mark zeros of affine
curvature at the threshold. The three highlighted arcs on the right have negative affine curvature.}

Put \(w=\rho^{-1/3}\). Since \(\dd t=\rho^{2/3}\dd\theta\), differentiating
\(T=(\cos\theta,\sin\theta)/w\) twice with respect to \(t\) gives
\[
    \mu=w^3(w''+w),\qquad
    w''+w=\frac{1+5\varepsilon\cos3\theta+4\varepsilon^2}
                       {(1+\varepsilon\cos3\theta)^{7/3}},
\]
where the primes on \(w\) denote \(\theta\)-derivatives. The minimum of the numerator
is \((1-|\varepsilon|)(1-4|\varepsilon|)\), and at the threshold its zeros
are isolated. Hence every five points lie on an ellipse exactly when
\(\lvert\varepsilon\rvert\le1/4\). The decagon in Figure~1 is obtained from the
middle oval by taking \(\theta=j\pi/5\) for \(j=0,\ldots,9\).

\sect{Can a closed curve give only hyperbolas?}\label{sec:H}

The hyperbolic half of Reznick's question has a short answer for closed
curves. In fact, every simple closed plane curve with no three collinear
points contains four points such that \emph{every} fifth point on the
curve completes them to an ellipse.

To see this, orient the curve. All cyclically ordered triples have the
same orientation, since the space of such triples is connected and the
signed area never vanishes. Thus in any finite sample all other points
lie on one side of each edge joining consecutive points. The sample is
in strictly convex position. As in Section~\ref{sec:area}, the curve is
the boundary of a strictly convex body.

Inscribe a parallelogram in this boundary. Indeed, the lengths of parallel
chords vary continuously from zero to a positive maximum and back to zero.
Two chords of the same positive length on opposite sides of a maximizer
supply the four vertices. Translate their center to the origin and write
the vertices as \(\pm v,\pm w\) for two linearly independent vectors \(v,w\).

A conic through these four points and any fifth boundary point has no
linear term, as one sees by subtracting its equations at opposite vertices.
It cannot be a parabola. If it were a hyperbola, central symmetry would
interchange its branches, so both branches would be represented. By Section~\ref{sec:bad}, this is impossible for five points in strictly
convex position. The conic is therefore an ellipse.

\medskip
\noindent{\small\textbf{Acknowledgment.} OpenAI's ChatGPT assisted with the mathematical
arguments, literature searches, checks, and preparation of the manuscript and figures.\par}

\end{document}